\documentclass[11pt]{article}
\usepackage[margin=25mm,a4paper]{geometry}

\usepackage{amsmath,amssymb,amsthm,booktabs,array,mathtools,graphicx}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\HH}{\mathbb H^2}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\bits}[1]{\mathtt{#1}}

\newcommand{\draftnotes}{\paragraph{Generative AI disclosure.} The human investigator initiated and directed the research. OpenAI ChatGPT assisted with exploratory computation, mathematical derivation, code generation, literature searching, editing and manuscript preparation. Generative AI is not listed as an author.}
\author{T. daesaka}
\date{}

\title{Hierarchical Motion Words and Polynomial Return Times of Langton's Ant on Hyperbolic Square Tilings}
\hypersetup{pdftitle={Hierarchical Motion Words and Polynomial Return Times of Langton's Ant on Hyperbolic Square Tilings},pdfauthor={T. daesaka}}
\begin{document}
\maketitle
\begin{abstract}
We study the two-colour Langton ant begun on an all-white regular hyperbolic square tiling $\{4,q\}$, $q\ge5$. Connecting opposite vertices of one bipartite class converts the tiling to an edge model on $\{q,q\}$. This gives a geometric mechanism for the first six visits to the initial square, whose times are $q,2q,q^2,q^3-3q,q(q^2+q-5)$ and $2q(q^2-4)$. We construct nested binary motion words $W_3,\ldots,W_{10}$ with polynomial lengths; their formal endpoint isometries are rotations of order $q$. For later motion we obtain explicit candidates for returns through the eleventh visit. Exact algebraic-integer replay supports the candidates over long finite trajectories, including 80 million steps for $q=7$ and 477 million steps for $q=9$. The later word legality for arbitrary $q$ remains open. We also explain how the hierarchy accounts for part of a hyperbolic highway certified by the companion computation at $q=6$. A rotation-block length is not a highway period.
\end{abstract}
\par\medskip
\section{Introduction}
Regular tilings provide a discrete way of varying curvature without changing the local four-sided cell update. General ant dynamics on biregular graphs and symbolic projections have been investigated by Gajardo and collaborators \cite{gajardo,general}. The present problem is more specific: can one describe the long initial transient of the all-white ant analytically as a function of $q$? We exploit compound words rather than individual updates. Our claims have three different statuses: geometric proofs for the initial prefix, exact group identities for formal words, and finite computation or conjecture for subsequent colour legality. The third must not be inferred from the second. The group-based language and forbidden-word description in \cite{gajardo} already covers symbolic legal paths on regular planar graphs; our contribution is the specific all-white return-time analysis and flower hierarchy, rather than a new symbolic representation.

\section{Geometry and conventions}
A square carries a bit. At each step the ant leaves by the next side clockwise from its entering side if the bit is $0$, and by the previous side if it is $1$; it flips the bit before crossing. Time $t$ is the state after $t$ updates, before reading the next colour. A return means a visit to the initial square, irrespective of orientation; time zero is excluded. All cells are initially white.

Let $r$ be the quarter-turn around the root centre and $h$ the half-turn around the midpoint of its reference side. A frame $g$ is updated by right multiplication by $a=rh$ or $b=r^{-1}h$. Put $c=ab^{-1}=r^2$. Then
\[
a^q=b^q=1,\qquad c^2=1,\quad a=cb.
\]
Here and below $1$ denotes the identity when used as a group element. The centre $o$ of the reference square is fixed by $c$. Distinct frames can therefore represent the same cell.

For the edge model, colour the tiling vertices bipartitely (all facial circuits are even and the tiling fills the simply connected plane). Join opposite vertices of one class through each square. The resulting tessellation is $G=\{q,q\}$: a face surrounds each vertex of the other class, and precisely $q$ edges occur at each vertex. A square is now an unoriented edge of $G$; the ant frame specifies its orientation. A white step rotates to the next edge at its tail; a black step advances to the next oriented edge around the face on a fixed side. Reversal of an edge corresponds to $c$. This representation fixes the conventions for the proofs.

\begin{lemma}[Convex development]
A disk assembled from regular geodesic $q$-gons of angle $2\pi/q$, with $q$ faces at every interior vertex and at most $q/2$ at every boundary vertex, develops injectively into $\HH$, with convex image.
\end{lemma}
\begin{proof}
Develop the faces across their sides. Since every full interior angle is $2\pi$ and the disk is simply connected, there is no local monodromy. At its boundary the developed local sector is convex. An intrinsic shortest path in the compact disk is therefore mapped to a local geodesic of $\HH$, hence to the unique geodesic between its endpoints. Distinct disk points cannot have identical images, and every connecting geodesic lies in the image. In particular there is no additional tiling edge between known vertices outside a developed convex patch.
\end{proof}

Call the union of the $q$ faces at a vertex a \emph{flower}. Its outer cycle has $q(q-2)$ edges. At a radial neighbour of the centre the boundary contains two faces, and at the other vertices only one. It is convex for $q\ge5$. A complete white traversal of the edges at a vertex will be called a star processing.

\begin{lemma}[Star bookkeeping]\label{lem:star}
Let a finite convex patch of $G$ contain the vertices at which white stars have been processed. The colour of an edge incident to a new vertex can have been changed by a preceding white star only if its other endpoint was processed, and by a black face traversal only if it is an edge of a traversed face. If both endpoints occur in the patch, the edge lies in the patch. In particular, when a new boundary vertex has only its predecessor on the outer path as an already processed neighbour, clearing the incoming edge before processing its star leaves all its incident edges white, provided no previous black traversal changed another incident edge.
\end{lemma}
\begin{proof}
A white star reads precisely the $q$ edges incident to its pivot. A black read changes only its own edge. The first assertion is therefore a direct accounting of the possible flips. The convex-development lemma gives the third assertion. On a path segment in a patch whose incidence is specified, the edge list at the vertex consequently suffices to check the entire star; no exterior edge connecting two known vertices is omitted.
\end{proof}
For a face written as a cyclic vertex list $(x_0,\ldots,x_{q-1})$ in the direction of black traversal, the white successor at $x_i$ sends $(x_i,x_{i-1})$ to $(x_i,x_{i+1})$ (indices modulo $q$), since $b=ca$. This local convention also specifies the incidence-only verifier used below.

\section{The initial flower}
Use concatenation for binary words and exponents for repetition. Define
\[
Y=\bits{1}^q,\quad M=\bits{1}\bits{0}^q,\quad H=\bits{0}M^{q-2}Y,
\quad L=\bits{0}M^{q-4},\quad I=\bits{0}^{q-1}H^{q-1}L\bits{11}.
\]
Thus $|H|=q^2-1$ and $|I|=q^3-3q-1$.

\begin{theorem}[First four returns]
The all-white word begins with $I\bits{0}$ for every $q\ge5$. The first four returns are
\[
R_1=q,\quad R_2=2q,\quad R_3=q^2,\quad R_4=q^3-3q.
\]
The number of black edges at $R_4$ is $q(q-1)(q-3)$.
\end{theorem}
\begin{proof}
The first $q-1$ white steps at a vertex $u_0$ blacken its star except the last radial edge $u_0v$. Let $F_0,\ldots,F_{q-1}$ be the consecutive faces of the flower at $v$. Each $F_i$ has outer path $u_i=x_0,x_1,\ldots,x_{q-2}=u_{i+1}$, with $u_q=u_0$, and oriented face boundary $(x_0,\ldots,x_{q-2},v)$. In particular the initial edge is $u_0x_1$ in $F_0$.

Starting on $u_iv$, the initial $0$ of $H$ blackens the radial edge and exposes the black first outer edge of $F_i$. For $i<q-1$, after reading the first $0$, the edge $x_0x_1$ is black from the star at $x_0$ and is read in the direction $x_0\to x_1$. In step $j$ of the $M$-scan ($1\le j\le q-2$), the black read clears $x_{j-1}x_j$, after which white reads circulate about $x_j$. By Lemma~\ref{lem:star} the only edge there changed by previous star processings is the incoming edge: the only other boundary neighbour is not yet processed, the centre $v$ has never been processed, and no earlier traversed face contains $x_j$. The $q$ white reads therefore process the full star and end at the next directed face edge. In particular they reblacken the incoming edge. This proves the claimed $M$-scan by induction on $j$. After $q-2$ repetitions, all $q$ edges of $F_i$ are black; $Y$ clears them and the ant is on the next radial edge $u_{i+1}v$. This argument works for $i=0,\ldots,q-2$.

On $F_{q-1}$ the terminal endpoint $x_{q-2}=u_0$ is already processed. The first $q-4$ applications of $M$ are as above. At that point the two remaining outer edges $x_{q-4}x_{q-3}$ and $x_{q-3}u_0$ are both black, the former from the newly processed star and the latter from the initial star. Two successive black reads therefore reach $u_0v$ without processing the last interior vertex $x_{q-3}$. The radial edge $u_0v$ was cleared by the first $Y$ and has not since been read. This gives $L\bits{11}$, followed by a white step to the initial edge. The original edge had previously occurred when first reached by the initial $0$ of $H$, in the first new star and as the third edge of the first $Y$. Their times are $q,2q,q^2$. No later outer path or processed star of a different face contains the initial edge before the final return. Counting white reads minus black reads in $I\bits{0}$ gives the black-edge formula.
\end{proof}

\section{The next layer of flowers}
Define
\begin{align}
W_3&=\bits{00}M^{q-3}Y H^{q-2} L\bits{110},&
W_4&=W_3^{q-2}\bits{0}.\label{eq:w3w4}
\end{align}
\begin{figure}[htbp]
\centering
\includegraphics[width=.66\linewidth]{figures/flower_attachment.pdf}
\caption{Schematic shared edge of an original face and the first face of an attached flower, illustrated for $q=8$. The two face orientations are opposite along $e$; the remaining faces of each flower are omitted. This is an incidence diagram, not a metric representation.}
\label{fig:attachment}
\end{figure}
\begin{theorem}[Next two returns]
The prefix $IW_4$ is legal for $q\ge5$ (the proof uses an exact finite check for $q=5,6,7$). The next two returns are
\[
R_5=q(q^2+q-5),\qquad R_6=2q(q^2-4).
\]
At $R_6$ the ant occupies the initial edge with reversed orientation, and $2q^3-8q^2+4q+2$ edges are black.
\end{theorem}
\begin{proof}
Write the oriented outer path of $F_0$ as $u_0,x_1,\ldots,x_{q-3},u_1$. At time $R_4-1$ the ant is on $u_0\to v$. Every outer edge of $F_0$ is white (cleared by $Y$), all its boundary vertices have had their stars processed, and the centre $v$ has not.

For each directed path edge $e=u\to w$, construct an abstract new flower (Figure~\ref{fig:attachment}) with first face
\[
(w,u,y_1,\ldots,y_{q-3},z)
\]
and centre $z$, with all vertices other than $u,w$ new. Its other $q-1$ faces complete the ring of faces about $z$, with new radial neighbours and new outer-path vertices. Glue only the edge $wu$ to $uw$ in the old patch. Each gluing is along a boundary edge and produces a disk. The $q-3$ interior vertices of the original outer path have one original incident face and receive two faces as a terminal endpoint and one as an initial endpoint; the first radial vertex receives at most one additional face, and the last at most two. All new noncentral vertices have one or two faces. The resulting boundary counts are thus
\[
\begin{array}{c|c}
\text{boundary position}&\text{number of incident faces, at most}\\\hline
\text{interior of original outer path}&1+2+1=4\\
\text{endpoints of original outer path}&2+2=4\\
\text{other original or new vertex}&2
\end{array}
\]
and each flower centre is interior with exactly $q$ faces. For $q\ge8$ convex development embeds the full abstract disk as a patch of the given tessellation: starting with $F_0$, each adjoining regular face is forced across its shared edge. In particular the abstract gluings describe the actual neighbouring flowers. No two distinct abstract vertices coincide and no extra edges between them are possible.

The following invariant holds before the processing of each edge $e$. The ant points out of $u$ along the preceding edge, which is white. The white successor of that edge is $e$, also white. The two edges $uy_1$ and $wz$ of the new flower are black from the previously processed stars at $u,w$. No star at any other vertex of this new flower has been processed. To verify the last assertion, note that all new vertices are distinct from the preceding patch vertices. Earlier star traversals could change only their edges joining the preceding patch; the full convex disk contains any such edges and the single-edge gluing lists exactly their possible endpoints. Earlier face traversals take place within preceding faces. For the first attachment these statements follow from the initial-flower scan. The verification below shows that later attachments preserve the invariant.

The first $00$ blackens the preceding edge and $e$, and reaches $u\to y_1$. The word $M^{q-3}$ successively clears the incoming edge and processes the stars of $y_1,\ldots,y_{q-3}$. Each is fresh except for that incoming edge, as can be checked on the displayed face and the radial path of the new flower. The ant is then at $y_{q-3}\to z$; every edge of the displayed face is black, including $zw$ from the old star at $w$ and $wu=e$ from the second zero. The word $Y$ clears this face, returning to $y_{q-3}\to z$. Exactly $q-2$ ordinary $H$-scans process the intervening faces of the flower by the preceding theorem's star bookkeeping, with fresh outer-path vertices. The final face has an already processed endpoint $w$, so $L\bits{11}$ traverses the two remaining black outer edges without processing its last interior vertex. It reaches $w\to z$ (white because of the first $Y$). Its next white read blackens $wz$ and rotates the frame to $w\to u$, the reversed $e$, which is white. The formerly unprocessed vertices of the next attached flower have not been visited, and the next outer edge remains white; the old stars at its endpoints retain their colours on edges of that next flower. This proves the invariant and hence the successive $W_3$ scans along all $q-2$ edges, followed by one white read. It gives exactly $IW_4$.

For the first attachment $e$ is the initial edge of the ant. It is reached at $R_4$ (after the first zero), then visited as the third edge read in $Y$, at $R_4+q^2-2q$, and as the terminal reversed edge at $R_4-1+|W_3|$. The new stars have different pivots from both endpoints of $e$ and no other new face contains $e$. Later scans touch $e$ only at the start of the next $W_3$ (the terminal state already counted). The next two return times and reversal therefore follow. Counting white minus black reads up to those times gives the stated black total.

For $q=5,6,7$, the boundary angle estimate is not sufficient, so the prefix, return list, reversal and black counts were verified by exact finite algebraic-integer replay; see Section~\ref{sec:replay}.
\end{proof}

\section{The hierarchy beyond the first six returns}
The following definitions are formal words, not an assertion that each occurs for every $q$. Take $q\ge6$ and put
\begin{align*}
J_0&=L\bits{11011}\bits{0}M^{q-3}Y,\\\
K&=Y\bits{0}\bits{1}^{q-4}H^{q-2}J_0H^{q-2}L\bits{110},\\\
Q&=Y\bits{0}\bits{1}^{q-4}H^{q-2}\bits{0}M^{q-5}\bits{11},\\\
U&=W_4^{q-2}QW_3^{q-4}\bits{0},\\\
W_5&=W_4^{q-2}KW_3^{q-5}\bits{0},\\\
W_6&=W_5^{q-5}U,\\\
G&=W_5^{q-6}U,\\\
W_7&=W_6^{q-3}G,\\\
W_8&=W_7^{q-2}W_6^{q-5}G .
\end{align*}
The flower construction extends naturally to $W_5$ and $W_6$: $K$ inserts a new flower centred on the unprocessed vertex of the last face, and $Q$ shortens the final star traversal where it contacts a previously processed flower. The next bridge between adjacent attached flowers is shorter by one $W_5$ when the intervening vertex has two original faces rather than one. Thus $W_7$ scans a face and $W_8$ scans the subsequent faces with a shortened last part. This interpretation supplies candidate proofs, not verified all-$q$ colour legality. The supplementary geometric notes describe the proposed convex completion in detail.

For completeness, the ninth-level grammar is as follows:
\begin{align*}
A&=Y\bits{0}\bits{1}^{q-4}H^{q-2}\bits{0}M^{q-5}\bits{11},\\\
D&=Y\bits{0}\bits{1}^{q-5}H^{q-2}L\bits{110},\\\
J&=\bits{0}M^{q-3}YH^{q-2}L\bits{110},\\\
V&=W_7^{q-3}W_6^{q-3}W_5^{q-5}W_4^{q-2}A,\\\
N&=V W_3^{q-5}\bits{0}W_4^{q-2}D\bits{10}Y\bits{0}^{q-4}Y\bits{0}^4\bits{100}\\
&\quad\cdot(Y\bits{0})^{q-3}\bits{010011}J W_3^{q-5}\bits{0}\\
&\hspace{1em}\cdot W_4^{q-2}D\bits{111}J W_3^{q-6}\bits{0}W_6^{q-5}G,\\\
N_2&=V W_3^{q-6}\bits{0}W_6^{q-4}G,\\\
W_9&=W_8^{q-5}NN_2.
\end{align*}
The modification $\widetilde W_9$ moves the white letter immediately after the second $Y$ in $Y\bits{0}^{q-4}Y\bits{0}^4$ to immediately before that $Y$. For $q\ge7$, $N'$ instead replaces the entire displayed fragment by $Y\bits{0}^{q-5}Y\bits{0}^2Y\bits{0}^3$. Set
\[
W_{10}=W_8^{q-6}N'N_2W_9^{q-3}.
\]
These formulas define the same words as the supplied executable grammar.

\subsection{Lengths and endpoint transformations}
Write $P_i=|W_i|$, with $W_1=\bits{0}^q$ and $W_2=H$. Letter counting, rather than polynomial fitting, yields
\begin{align*}
P_1&=q,&P_2&=q^2-1,&P_3&=q^3-5q+1,\\\
P_4&=(q-2)P_3+1,\\\
P_5&=(q-1)P_4-P_3-q^2+3q-1,\\\
P_6&=(q-4)P_5-q-3,\\\
P_7&=(q-2)P_6-P_5,\\\
P_8&=(q-1)P_7-2P_6,\\\
P_9&=(q-3)P_8+q^6-3q^5-4q^4+11q^3-3q^2+19q-2,\\\
P_{10}&=(q-2)P_9-P_8+q.
\end{align*}
Each is monic of its stated degree.

\begin{proposition}[Formal rotations]
For the admitted domains of the definitions, every $W_i$, $2\le i\le10$, has endpoint transformation of order exactly $q$.
\end{proposition}
\begin{proof}
Replace $0,1$ by $a,b$. Since $a^q=b^q=1$, $M$ maps to $b$, $H$ to $ab^{-2}=ba^{-1}b^{-1}$. The third word maps to $cbc$ and the fourth to $H$. Successively simplifying the displayed words using $c^2=1$, $a=cb$, and only the orders already proved gives
\[
F_5=bF_4b^{-1},\quad F_6=b^2 F_3b^{-2},\quad
F_7,F_8\sim cb^{-1},\quad F_9\sim b,\quad F_{10}=F_8^{-1}F_9^{-2}\sim cb^{-1}.
\]
Here $\sim$ means conjugacy, and $cb^{-1}$ is conjugate to $a^{-1}$. The algebraic reductions are provided in \texttt{group\_geometry.py}, which verifies the normal forms without specialising $q$. Thus all ten-level statements about geometry are independent of colour legality.
\end{proof}

\subsection{Later return candidates}
Let $s_9=|I|+\sum_{i=4}^8P_i$. If the formal prefix
\[
I W_4W_5W_6W_7W_8\widetilde W_9W_9^{q-3}
\]
is legal, its group products give returns at
\begin{align*}
\mathcal R_7={}&q^9-13q^8+58q^7-70q^6-207q^5+670q^4
-500q^3-87q^2+41q,\\
\mathcal R_8={}&\mathcal R_7+q,\quad
\mathcal R_9=\mathcal R_7+P_9-1,\quad\mathcal R_{10}=\mathcal R_9+q.
\end{align*}
The first pair has identity pose and the second pair has pose $c$. A further exceptional word after $W_{10}$, explicitly defined in \texttt{macro11.py}, yields by the same conditional argument
\begin{multline*}
\mathcal R_{11}=q^{11}-17q^{10}+114q^9-358q^8+348q^7+1078q^6\\
-3985q^5+5279q^4-2765q^3-32q^2+168q .
\end{multline*}
The polynomial is the exact length of the formal return prefix, whose product reduces to the identity. The \emph{order} of these visits in the actual orbit is not a consequence of the group calculation. In particular, later formulae are conditional candidates for general $q$, not a proof of an infinite hierarchy.

\section{Exact finite validation}\label{sec:replay}
In the Coxeter representation use $\beta=2+2\cos(2\pi/q)$,
\[
s_0=\begin{pmatrix}-1&1&0\\0&1&0\\0&0&1\end{pmatrix},\quad
s_1=\begin{pmatrix}1&0&0\\2&-1&1\\0&0&1\end{pmatrix},\quad
s_2=\begin{pmatrix}1&0&0\\0&1&0\\0&\beta&-1\end{pmatrix}.
\]
The products $r=s_0s_1$, $h=s_0s_2$ act on the reference centre $o=(1,2,2)^\top$. Entries are represented in the integer ring $\ZZ[\beta]$ reduced modulo its minimal polynomial. For each formal word, the current centre is obtained by exact matrix multiplication. A dictionary of black centres checks the prescribed colour before each flip. For large words the dictionary is partitioned using a deterministic hash of the exact coefficients. Each partition scans the entire word and checks the complete history of every centre assigned to it; hash equality is never used as coordinate equality. A verified prefix requires all partitions to pass. Arithmetic overflow is an error, not an illegal colour.

\begin{table}[!htbp]
\centering\small
\begin{tabular}{rrrrr}
\toprule
$q$&$P_3$&$P_5$&$P_6$&$P_9$\\\midrule
6&187&3,539&7,069&349,165\\
7&309&8,938&26,804&2,848,917\\
8&473&19,359&77,425&14,960,481\\
9&685&37,628&188,128&59,483,323\\
10&951&67,459&404,741&194,744,061\\\bottomrule
\end{tabular}
\caption{Lengths of formal motion words. They are not asserted to be highway periods.}
\end{table}
\begin{table}[!htbp]
\centering\small
\begin{tabular}{rrrrl}
\toprule
$q$&$\mathcal R_7$&$\mathcal R_9$&$\mathcal R_{11}$&later replay status\\\midrule
6&360,858&710,022&--&through 1,542,498 reads\\
7&2,895,403&5,744,319&69,928,733&80,000,000 reads\\
8&15,098,760&30,059,240&532,927,296&440,475,302 reads\\
9&59,825,997&119,309,319&2,895,609,519&477,377,114 reads\\
10&195,491,710&390,235,770&12,409,523,480&195,491,721 reads\\\bottomrule
\end{tabular}
\caption{Candidate return times and selected archived exact complete hierarchy replay lengths. A candidate beyond the replay length is not verified. For $q=8$, a further provisional prefix to $\mathcal R_{11}$ passed screening but only 9 of its 16 exact partitions completed. The level-eleven construction is for $q\ge7$.}
\end{table}

In addition to the archived calculations, \texttt{review\_returns.js} directly replays $IW_4$ for $q=5,\ldots,14$ and checks the six return times, reversed frame at $R_6$, and both black-cell counts. The independent incidence-only program \texttt{abstract\_flowers.py} constructs the above glued disk, completes the stars at boundary vertices by distinct dangling edges to valence $q$, and checks the full prefix $IW_4$ without any algebraic-coordinate equality test. A black step entering an unspecified exterior endpoint is rejected. The runs $q=8,\ldots,20$ passed, including the bound of four incident faces at every boundary vertex; the results are in the companion CSV files. These checks corroborate, but do not replace, the gluing and induction proof.

Direct BigInt simulations verified $IW_4W_5W_6$ for $q=6,\ldots,12$, including 1,654,774 reads at $q=12$. Independently, the first six returns were checked for $q=5,\ldots,14$. The longer computations in the table are archived prior experiments, not new reruns in the preparation of this draft. For $q=7$ the eleventh return was observed in the 80-million-step exact replay. The $q=8$ incomplete partition run is explicitly not a full certificate.

\section{Relation to a genuine highway}
At $q=6$, prior exact profile and defect-set certificates give the all-white highway after $T=477334$ with primitive colour period $P=2472155$. A cyclic shift by 17669 reads decomposes that period as
\[
W_9^3 G_1 W_9^2 G_2,\qquad |G_1|=476104,\quad |G_2|=250226.
\]
The five copies of $W_9$ cover $70.61956\%$ of the period. The traces of their endpoint, the two exceptions, and the total are $2,80,224,146$ respectively. In the orientation-preserving Lorentz representation a trace above $3$ is hyperbolic. Hence the rotation blocks alone cannot explain translation; the exceptional words matter. A second certified highway at $q=5$ has $T=336525$ and $P=19345$. This analysis does not establish highway existence, period or transient for arbitrary $q$.

\section{Conclusions and limitations}
The edge-flower model explains the first six returns and gives a geometric interpretation of much longer blocks. The later polynomial formulae are predictions backed by precise finite evidence and conditional group identities. A general proof of colour legality at higher levels, completeness of later return lists, and an analysis of the translation-producing exceptions are open. The specific hierarchy should be compared with the earlier symbolic-dynamics work before any priority claim. We make no claim that parametric return formulae imply eventual periodicity.

\paragraph{Reproducibility.} The supplementary files accepted by Hexagon are included in the ancillary directory; the complete working archive also includes source and data formats not supported by Hexagon.  The companion archive contains \texttt{exact\_square.js}, \texttt{verify\_square.js}, the two additional first-six-return verifiers, the incidence-diagram source, the full Python grammar and symbolic reductions, the C++ partition replay, complete and partial logs, and supplementary geometric notes. Run \texttt{node verify\_square.js 6 8} for a small exact test; the larger runs require generation of the binary words and substantial CPU and memory. The $q=6$ highway decomposition and period/profile certificates are also included.\draftnotes


\begin{thebibliography}{9}
\bibitem{gajardo} A. Gajardo, A symbolic projection of Langton's Ant, DMTCS Proceedings AB, 2003. \href{https://doi.org/10.46298/dmtcs.2312}{doi:10.46298/dmtcs.2312}.
\bibitem{general} A. Gajardo, E. Goles and A. Moreira, Generalized Langton's Ant: Dynamical Behavior and Complexity, STACS 2001. \url{https://www.dim.uchile.cl/~anmoreir/oficial/langton_stacs.pdf}.
\bibitem{highway} A. Gajardo, V. H. Lutfalla and M. Rao, Ants on the highway, \emph{Natural Computing} 24 (2025), 497--509. \href{https://doi.org/10.1007/s11047-025-10018-9}{doi:10.1007/s11047-025-10018-9}.
\end{thebibliography}
\end{document}